\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Growth Spectra for Algebra Length}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Power and Stretched-Exponential Spectra for Algebra Length},
  pdfsubject={Finite multilinear identities and approximation of real exponents},
  pdfkeywords={Algebra length, growth spectra, multilinear identities, computable reals}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Power and Stretched-Exponential Spectra\\[3pt] for Algebra Length}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For a finite list of multilinear identities with integer coefficients, let $\Lambda(N)$ be the maximum length needed
to span a model of dimension at most $N$ by words in a generating subspace. We ask which
growth laws can be obtained by varying the list. Over a fixed finite field, the power
$N^q$ with $q>1$ occurs up to constant factors if and only if another list realizes
$\log_2\Lambda(N)\asymp N^{1-1/q}$. The same criterion applies to $N^q(\log N)^r$ for any
polynomial-time computable $r$. It requires bounded additive error in approximating $(1-1/q)m$ by the
largest normalized output of a nondeterministic machine on $1^m$ in time $2^{O(m)}$.
For $\log_2\Lambda(N)\sim cN^{1-1/q}$ the error must tend to zero and the positive
coefficient $c$ must be limit-computable. These conditions also suffice.
The realizing lists work over every field and can use a single bilinear product.
The proof separates verification of a vertex from doubling along an edge and counts the
dimensions contributed by partially completed products.
\end{abstract}


\section{Two spectra for finite lists of identities}

How much can finitely many identities prescribe about the growth of an algebra's length? For
example, the orders $N^{3/2}$ and $2^{\Theta(N^{1/3})}$ occur for a single bilinear product,
with different defining identities. The relation between $3/2$ and $1/3$ persists for all real
exponents in the ranges below, including those for which neither order is attainable. We prove
the correspondence by giving an arithmetic description of both spectra.

\subsection{Length and approximation}

Fix a field $K$ and a finite signature of operations of positive arity, each linear in every
input. We assume neither associativity nor a unit. A word is a rooted ordered tree with the
indicated operations at its internal vertices. Its degree is the number of leaves. In
particular a unary operation does not change degree. A list $\mathcal R$ consists of finitely
many equations $f=0$, where $f$ is an integral linear combination of words on the same $d\ge2$
variables, each used once in each word. The number $d$ may vary between identities.
Coefficients are mapped into $K$. A model is a vector space with operations of the given
signature in which all the identities hold under every substitution.

If a subspace $S$ generates a nonzero finite-dimensional model $A$, let $L(A,S)$ be the least
$d$ for which the evaluations of words of degree at most $d$ on $S$ span $A$. Set
\[
 \Lambda_{\mathcal R}(N,k)=
 \max_{\substack{A\models\mathcal R,\ \dim A\le N\\
                  \langle S\rangle=A,\ \dim S=k}} L(A,S),
 \qquad
 \Lambda_{\mathcal R}(N)=\max_{1\le k\le N}\Lambda_{\mathcal R}(N,k).
\]
We use integer budgets $N\ge k\ge1$ and call $B=N-k$ the excess dimension budget. The zero
operations provide admissible examples. The maxima are finite by Lemma~\ref{lem:greedy}. All
logarithms have base two. Write $f\asymp g$ for two-sided positive constant bounds on $f/g$ for
large arguments, and $f\sim g$ for convergence of this ratio to one.

\begin{definition}\label{def:approx}
On input $1^m$, $m\ge1$, a nondeterministic Turing machine has at most $2^{Cm}$ steps on every
branch, for some fixed $C$. A branch rejects or prints an integer $j\in[0,m^2]$. Put
\[
 y(m)=\max\big(\{0\}\cup\{j/m:\text{some branch prints }j\}\big).
\]
For $0<\alpha<1$ let $\mathcal A_{\rm bd}$ consist of the $\alpha$ admitting such a machine
with $y(m)=\alpha m+O(1)$. Define $\mathcal A_{\rm van}$ by the requirement $y(m)=\alpha
m+o(1)$.
\end{definition}

Only the maximum is constrained. Equivalently, the best normalized value $j/m^2$
(with zero available) must approximate $\alpha$ to within $O(1/m)$ or $o(1/m)$,
respectively. The machine and the constant $C$ may depend on $\alpha$.
A real is \emph{limit-computable} if it is the limit of a
computable sequence of rationals, with no rate of convergence required. Polynomial-time
computability of a real means that error at most $2^{-n}$ can be achieved in time polynomial in
$n$.

\begin{theorem}[Power and stretched-exponential spectra]\label{th:main}
Fix a finite field. Let $q>1$, $\alpha=1-1/q$, and let $r$ be any polynomial-time computable
real. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There exists a finite list $\mathcal R$ with
$\Lambda_{\mathcal R}(N)\asymp N^q(\log N)^r$.
\item $\alpha\in\mathcal A_{\rm bd}$.
\item There exists a finite list $\mathcal S$ with
$\log\Lambda_{\mathcal S}(N)\asymp N^\alpha$.
\end{enumerate}
For every $c>0$ we also have
\begin{equation}\label{eq:sharp}
 \exists\,\mathcal R\quad\log\Lambda_{\mathcal R}(N)\sim cN^\alpha
 \quad\Longleftrightarrow\quad
 \alpha\in\mathcal A_{\rm van}\ \text{and }c\text{ is limit-computable}.
\end{equation}
For each law the criterion is unchanged if one restricts to one bilinear product,
or to finitely many bilinear products with cubic identities only. It is also unchanged
if one replaces $\Lambda(N)$ by $\Lambda(N,k)$ for any fixed positive integer $k$.
\end{theorem}

The lists in \textup{(i)} and \textup{(iii)} can be chosen separately. In
\eqref{eq:sharp} the equivalent is for the logarithm, so it need not give
$\Lambda_{\mathcal R}(N)/2^{cN^\alpha}\to1$. In both restricted settings the constructed
lists consist only of monomial zeros and equalities between two words. For each target law, each of the two constructions supplies one list that works
over every field. For a prescribed generating dimension the estimates use $B=N-k$
in place of $N$ and hold uniformly for $k\ge1$ as
$B\to\infty$. This also characterizes the laws required over all fields at once. We make no
necessity claim for an individual infinite field.

\begin{example}\label{ex:example}
Every polynomial-time computable $\alpha\in(0,1)$ belongs to $\mathcal A_{\rm van}$.
Approximate $\alpha$ within $m^{-2}$ and round $m^2$ times the approximation to an integer,
clipping if necessary. Thus $\alpha=1/3$ gives the opening example, and the corresponding
stretched equivalent allows any positive limit-computable coefficient. For a noncomputable
example take
\[
 c=1+\sum_{e\in H}4^{-e},\qquad H\subseteq\{1,2,\ldots\}
\]
where $H$ is the halting set in a fixed enumeration. Dovetailing gives rational approximants.
Knowledge of $c$ with arbitrary precision would decide successive digits, since the tail after
digit $e$ is at most $4^{-e}/3$.
\end{example}
\paragraph{Computable exponents outside the spectrum.}
Every member of $\mathcal A_{\rm bd}$ is computable. Exhaust the finite computation tree
and use $y(m)/m$ with an integer $K$ such that $|y(m)-\alpha m|\le K$ for every $m$.
A finite number of exceptions can be absorbed by increasing $K$.

Conversely, computability alone does not suffice. Enumerate the triples of a machine
description and positive integers $C,K$, truncating each branch at $2^{Cm}$ steps and
discarding malformed outputs. Start with a closed rational interval inside $(0,1)$
of positive length. For a triple and current interval of length $\delta$, choose $m$
with $2K/m<\delta/3$. Exhaust the truncated tree. At least one of the two closed outer
thirds of the interval misses
$[y(m)/m-K/m,y(m)/m+K/m]$. Keep the leftmost such third. The lengths decrease by a factor of three, so
the unique point $\alpha$ in the nested intervals is computable. It violates the proposed
bound for every triple. Hence this $\alpha$ and the computable $q=1/(1-\alpha)$
fail the corresponding existence tests in Theorem~\ref{th:main}. This argument leaves open whether
$\mathcal A_{\rm bd}$ and $\mathcal A_{\rm van}$ differ.

\subsection{Relation to other growth problems}

Guterman and Kudryavtsev study the possible lengths of unital algebras in a given
dimension \cite{GK}. They also give conditions implying a linear bound on length
\cite{Slow} and prove such a bound for commutative Jordan algebras in characteristic
different from two \cite{Jordan}. Here we vary the dimension while keeping one list of
identities fixed, and classify two families of superlinear growth laws.

We use the generating subspaces, excess dimension and context ranks of \cite{Li1}.
The realization theorem of \cite{Li2} includes all superlinear regularly varying laws
under its monotonicity hypothesis, without requiring a finite list. Finiteness changes
even the question for pure powers. There are only countably many finite integral lists,
and the preceding argument excludes some computable powers as well.
Growth of the span of short words in one infinite-dimensional algebra, studied for
example in \cite{Greenfeld}, measures a different function.

Sapir, Birget and Rips \cite{SBR} and Sapir \cite{Sapir} connect the isoperimetric
spectrum of finitely presented groups with the complexity of approximating real numbers.
The group invariant and the approximation bounds there differ from ours.
Maximizing over nondeterministic outputs is classical \cite{Krentel}.
Here the normalization and the two error thresholds come from the dimension budget
for algebra length. We derive both directions without a complexity-class assumption.

\subsection{Proof strategy}
Section~\ref{sec:necessary} obtains the machine from a finite algebra. For the converse we use
a graph on words of width $h$. One edge permits one doubling of length at a cost asymptotic to
$\gamma h^4$ dimensions. A separate chain supplies a linear factor in the power case. The
resulting optimization is
\[
 \max_{h\ge2}\min\{P(h),\,B/(\gamma h^4)\},
\]
where $P(h)$ counts edges in a longest walk, starting anywhere. Section~\ref{sec:applications}
proves sufficiency from a precise transfer theorem. The rest of the paper proves that theorem.
The main issue for ordinary powers is that only $O(\log h)$ doublings are available, although
verifying a candidate vertex may take far more time. For the sharp stretched equivalent we must
also determine $\gamma$ after the operation symbols are encoded by one product.

\section{Reading approximations from finite algebras}\label{sec:necessary}

\begin{lemma}[Computing a length]\label{lem:greedy}
Given a basis table in dimension $n$ and a basis of a $k$-dimensional subspace, one can test
generation and compute length in polynomial time over a fixed finite field. If the maximum
arity, increased to at least two, is $a$, the length is at most $a^{n-k}$ over any field.
\end{lemma}
\begin{proof}
Start with the given $k$ vectors of weight one. Among all operations on tuples of current basis
vectors whose value lies outside their span, append a value minimizing the sum of input
weights. Assign it that sum. If none exists, the span is closed. Appended weights never
decrease. A newly available tuple contains the latest vector, and any older candidate outside
the enlarged span was eligible before.

Each vector has a word of the assigned weight on the original basis of the subspace.
Conversely the value of any operation on final
basis vectors belongs to the span at weights at most the sum $w$ of their weights. Indeed all
its inputs were present after the last addition of weight at most $w$. An output outside that
span would have forced another addition by then. Induction on trees now proves the converse for
all words, including those with unary vertices. Thus the largest assigned weight gives the
length when the final span is the algebra. Each addition increases the current maximum by a
factor at most $a$. With fixed arities only polynomially many tuples and field operations are
needed, and the weights use $O(n)$ bits.
\end{proof}

At $N=2^m$ guess $n\le N$, $k\le n$ if free, and all structure constants over the fixed finite
field. A change of basis lets us take the first $k$ vectors as a basis of the generating subspace. Check every identity
on all tuples of basis vectors and apply Lemma~\ref{lem:greedy}. Reject failures. This takes
$2^{O(m)}$ bit operations, since the list and field are fixed. The greatest successful length
$w$ is the required maximum. For prescribed $k$ and $N<k$ set the output and any finite-budget
approximations below to zero. For prescribed $k$ one has $(2^m-k)/2^m\to1$, so the
calculations also apply with the excess budget in the growth estimates.

\paragraph{Ordinary powers.}
For each successful guess compute
\[
 z=\log w-r\log m,\qquad
 Y=m\left(1-\frac{m}{\max(m,z)}\right).
\]
Replacing the two logarithms by their floors and $r$ by a rational within $1/m$ costs only a
bounded error in $z$. The function of $z$ is nondecreasing and $1$-Lipschitz. The true maximum
of $z$ is $qm+O(1)$, so rounding $Y$ to the allowed grid gives a maximum $\alpha m+O(1)$.

\paragraph{Stretched orders and coefficients.}
For a successful length put $u=\max(1,\lfloor\log w\rfloor)$. Use the monotone approximation
\[
 F_m(w)=\frac{\lfloor\log(u^m)\rfloor}{m}.
\]
It uses integer bit lengths only. At a maximizing branch the absolute difference from $\log\log
w$ is $O(1/u+1/m)$ as $w\to\infty$. Under (iii) the largest value $F(m)$ is $\alpha m+O(1)$.
Clipping into $[0,m]$ gives the claim, since $0<\alpha<1$. Although $w$ can be
exponential in $N$, its bit length is $O(N)$, and $u^m$ has only $O(m^2)$ bits.

Under the equivalent in \eqref{eq:sharp}, $F(m)=\alpha m+\log c+o(1)$. Exhaustive search
computes the rational sequence
\[
 d(j)=2F(j)-F(2j)\longrightarrow\log c .
\]
This proves limit computability of $c$ by rational approximation of $2^{d(j)}$ to error $1/j$.
Run a program printing successive $d(j)$ for just $m$ steps and use the last completed output
$d_m^*$, initially zero. For each fixed index the program eventually finishes that
output, so the index of the last completed output tends to infinity. Consequently
$d_m^*\to\log c$, without any effective bound on the rate. Subtract this
same $d_m^*$ from every branch value $F_m(w)$ before clipping and rounding. The maximum is now
$\alpha m+o(1)$ within the original time bound. This proves all necessity assertions.

\section{From a numerical output to a growth law}\label{sec:applications}

\subsection{The transfer statement}

Let $R$ be a directed relation on equal-length words over a finite alphabet $\Sigma$, recognized by a
finite automaton reading the two words synchronously, as in automatic presentations
\cite{Automatic}. At width $h\ge2$ we keep only vertices passing a test $V$. The test may
impose a regular condition on the entire word and, separately, run a deterministic
multitape computation with the word and binary $h$ on read-only tapes. Only this latter
computation is subject to the $o(h)$ time bound, uniformly on inputs of length $h$ as
$h\to\infty$. The regular condition is checked by the automaton in a synchronous step. We allow arbitrary modifications at finitely many small widths, including
rejection of all words there. Write $P(h)$ for the greatest number of edges in a walk through
retained vertices, starting anywhere, with zero if there are no edges. Assume the induced
graphs are acyclic. For $X\ge0$ set
\begin{equation}\label{eq:envelope}
 E(X)=\max_{h\ge2}\min\{P(h),X/(h+1)^4\}.
\end{equation}
The second term tends to zero with $h$, so the maximum exists. The function is nondecreasing
and $E(\lambda X)\ge\lambda E(X)$ for $0<\lambda\le1$.

\begin{theorem}[Verified walks]\label{th:transfer}
There are finite lists of monomial zeros and binomial equalities of each of the following
forms. The number $\gamma$ is the dimension factor for that construction.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Signature and identities & $\gamma$\\ \midrule
Several bilinear products, only cubic identities & $2$\\
One bilinear product, code parameter $b$ & $5b+17$\\
\bottomrule
\end{tabular}
\end{center}
Here $b$ is any sufficiently large positive integer. For each constructed list there
is a constant $C\ge1$, independent of the field and of $N,k$, such that for $B=N-k\ge2$
\begin{equation}\label{eq:transfer}
 C^{-1} B\,2^{E(B/C)}\ \le\ \Lambda(N,k)\ \le\ C B\,2^{E(B)} .
\end{equation}
If $E(B)/\log B\to\infty$, these same lists satisfy
\begin{equation}\label{eq:sharptransfer}
                   \log\Lambda(N,k)\sim E(B/\gamma).
\end{equation}
For unrestricted generation use $B=N-1$. The one-product assertion also holds if the only
dependence of the graph and test on $b$ is a condition in $R$ fixing a separate track on each
word to the binary literal $b$ followed by a delimiter and blanks. The test may read this
track. In this variant the verifier is a single fixed machine with the same uniform time bound
on all literal tracks, including malformed ones. Any exceptions at small widths are fixed
independently of $b$.
\end{theorem}

The last provision allows the test to calculate the dimension factor of its own encoding.
Sections~\ref{sec:sync}--\ref{sec:one-product} prove the theorem. We first use it to finish the
classification.

\subsection{A graph of certified integers}

Choose rational $0<l<\alpha<u<1$ and set
\[
 t=\lfloor\log h\rfloor,\qquad m=\max(1,\lfloor t/D\rfloor),
\]
where $D$ is a sufficiently large fixed integer. A vertex carries a nonnegative integer $i$ in
canonical binary, least significant digit first, followed by a delimiter and blanks. It also
carries a string selecting a branch of the machine of Definition~\ref{def:approx}, with one
choice symbol per step. Choices after halting are ignored. In the sharp one-product
construction include the literal track from
Theorem~\ref{th:transfer}. The edge relation requires the formats and the literal on both
words, increments $i$ by one, and places no constraint on the new branch choices. A single
carry suffices to check increment, including growth of the digit string. Thus the relation is
synchronous and acyclic even before testing.

Given the choices, simulate the branch deterministically. Use $x=j/m^2$ clipped to $[l,u]$ and
use $l$ for rejection or invalid choices. Include a default choice giving $l$.
Reject all widths below a fixed threshold beyond which every branch fits. Such a threshold
exists since the time bound is $2^{Cm}$ and we take $D>C$. Write $x_h$ for
the greatest such $x$. Eventually $x_h=y(m)/m$. In the bounded and vanishing cases
respectively,
\begin{equation}\label{eq:precision}
          (x_h-\alpha)\log h=O(1)
       \qquad\text{or}\qquad (x_h-\alpha)\log h=o(1).
\end{equation}

The test accepts exactly when $i$ is at most a nonnegative integer target computed from the
other tracks. Require regular format throughout. Scan at most $t^2+1$ positions for each
numerical delimiter, rejecting if it is absent. The intended literal is fixed, and all target
indices have $O(t)$ digits for the intended literal. The cutoff ensures short work even for an
excessively large input index. Polynomial work in $t$ and a simulation of $2^{O(m)}$ steps
together take $o(h)$ time for large $D$. Thus for all large $h$ the longest walk has length
precisely the largest target. One maximizing choice string works at every integer from zero
through that target. An arbitrary start cannot increase the length.

\subsection{Ordinary powers}

For $v=x/(1-x)$ take the nonnegative part of the floor of
\[
         4v t+(v+r_t)\lfloor\log t\rfloor,\qquad |r_t-r|\le1/t ,
\]
using polynomial-time rational approximations. The expression increases with $x$. By
\eqref{eq:precision} the maximizing $v$ is $q-1+O(1/t)$, so
\begin{equation}\label{eq:ordinary}
 P(h)=4(q-1)\log h+(q-1+r)\log\log h+O(1).
\end{equation}
Put $T=\log B$. At the nearest integer to $a(B/T)^{1/4}$, for fixed $a>0$, the two entries in \eqref{eq:envelope} are
\[
        (q-1)T+r\log T+O(1),\qquad (a^{-4}+o(1))T.
\]
Choose $a$ small for a lower bound. For an upper bound take $a$ large enough that $a^{-4}<q-1$.
Use the budget term for larger widths and the eventually increasing main part of
\eqref{eq:ordinary} for smaller ones. This gives
\[
         E(B)=(q-1)\log B+r\log\log B+O(1).
\]
A constant rescaling of $B$ changes this by $O(1)$. The factor $B$ in \eqref{eq:transfer}
therefore gives exactly the ordinary power in Theorem~\ref{th:main}.

\subsection{Stretched exponentials}

For the equivalent let $c_h$ be the last positive rational completed in $t$ steps of a program
printing a rational sequence tending to $c$, initially one. Clip to a fixed positive rational
interval containing $c$ in its interior. Then $c_h\to c$. For the order alone use $c_h=1$ and
replace $\gamma$ by one in the target. In the sharp case use the appropriate $\gamma$ from
Theorem~\ref{th:transfer}.

For a branch with rational $x=p/d$ in lowest terms take the greatest integer $z\ge0$ such that
\begin{equation}\label{eq:integer}
              z^{d-p}\le c_h^d\gamma^p h^{4p}.
\end{equation}
For the literal variant compute $\gamma=5b+17$ directly from the indicated digits. Since
$d=O(t^2)$ and $c_h$ has $O(t)$ bits, clearing denominators on the right gives
integers of $O(t^4)$ bits even with a literal of up to $t^2$ bits. Doubling to bracket
the root and then using binary search takes polynomial time in $t$. For the fixed intended literal this target is the
floor of
\[
        (c_h\gamma^x)^{1/(1-x)} h^{4x/(1-x)}
        =c_h(c_h\gamma h^4)^{x/(1-x)} .
\]
This is increasing in $x$ for large $h$. With $\beta=4\alpha/(1-\alpha)$, \eqref{eq:precision}
gives $P(h)\asymp h^\beta$ in the bounded case. In the vanishing case it gives
\[
     P(h)\sim A h^\beta,\qquad A=(c\gamma^\alpha)^{1/(1-\alpha)}.
\]
Indeed the logarithmic error from $x_h-\alpha$ is bounded by a constant times $|x_h-\alpha|\log
h$, and losing less than one in a diverging target is negligible.

In the latter case the two bounds in \eqref{eq:envelope} balance at width asymptotic to
$H=(B/(\gamma A))^{1/(\beta+4)}$. Take the nearest integer for the lower bound. For widths
above $H$ use the dimension bound, and below it use $P(h)\le(1+\varepsilon)Ah^\beta$ outside a
fixed finite set. Letting $\varepsilon$ decrease to zero yields
\[
     E(B/\gamma)\sim A H^\beta
        =A^{1-\alpha}\gamma^{-\alpha}B^\alpha=cB^\alpha .
\]
The same comparison with constant bounds gives $E(B)\asymp B^\alpha$ in the bounded case.
Equations \eqref{eq:transfer} and \eqref{eq:sharptransfer} finish the proof of
Theorem~\ref{th:main}, subject to Theorem~\ref{th:transfer}.

\begin{example}[The two widths for $\alpha=1/3$]
For this rational exponent one can use $x=1/3$ directly. In the power case with $r=0$ the
target is $2t+\frac12\log t+O(1)$. The useful width is of order $(B/\log B)^{1/4}$. This gives
$\frac12\log B+O(1)$ doublings and length of order $B^{3/2}$. For $\log\Lambda\sim B^{1/3}$ use
the target $\lfloor\sqrt\gamma\,h^2\rfloor$. The useful width is now asymptotic to
$\gamma^{-1/4}B^{1/6}$. In particular, ignoring the encoding cost would give the wrong leading
coefficient.
\end{example}

\section{Two strings between successive branches}\label{sec:sync}

We now prove Theorem~\ref{th:transfer}. We first enforce edges, then add the vertex test. We
work throughout with $s=2$ tracks, keeping the letter $s$ in counts to show the contribution of
each track. The initial list has degrees three and four. We will remove degree four and,
separately, encode the list with one product.

\begin{center}
\small
\begin{tabular}{@{}lp{.64\linewidth}@{}}
\toprule
Part of the construction & Role in the dimension estimate \\ \midrule
Section~\ref{sec:sync} & Two independent comparisons give $(h+1)^4$ rows.\\
Section~\ref{sec:verify} & Testing a vertex adds only $O(h^3)$ directions per level.\\
Section~\ref{sec:bounds} & An initial chain supplies the factor $B$. Cubic identities require a
second family of rows.\\
Section~\ref{sec:one-product} & The stages of a code give disjoint contributions to rank.\\
\bottomrule
\end{tabular}
\end{center}

All types in the construction are indices on operation symbols. A request is the required
output type of a composite at the corresponding input. A bare leaf is unconstrained. In
particular the dimension estimates will apply to arbitrary models of the identities without any
prescribed decomposition of their vector spaces.

\subsection{Strings between branch vertices}
First make a finite automaton $D$ on the alphabet of pairs of letters from
$\Gamma=\Sigma\times\{0,1\}$. A word with constant bit zero represents its underlying string in
the order written. A word with constant bit one represents the reverse of its underlying
string. The automaton on a pair $(u,\operatorname{rev}v)$ accepts when $u,v$ have constant
opposite bits and the relation $R$ gives an edge from the string represented by $v$ to the
string represented by $u$. Here $\operatorname{rev}$ reverses the order of the letters. Indeed,
in one case the two underlying strings arrive in their original order and in the other both
arrive reversed. Exchange the two tracks as required, reverse the automaton in the second case,
take the union and determinize. Use a complete deterministic automaton with initial state
$q_0$, transition $\delta$ and accepting set $F$. This orientation lets us compare adjacent
strings outward from their common branch. Every walk lifts to such strings by alternating their
bits.

In a raw tree the binary branch letter is surrounded by strings of elementary steps. Each step
$A_x$ writes one letter $x\in\Gamma$ on one track, reading the tree upwards. It is a binary
product with the continuing subtree on the left and a single auxiliary input on the right. Call
the auxiliary input a \emph{marker}. We use two more kinds of steps $H,J_\rho$, with the same
two input positions. A pair $J_\rho H$, applied as $H$ then $J_\rho$, records one comparison of
two $A$ steps. The letter $H$ is shared by all records. In particular its intermediate output
must be included in the dimension.

Here are the types and the complete rules. A data type consists of $s$ pairs of flags. One pair
is written $(u,v)$, where
\[
 u\in\{0,I,E\},\qquad v\in\{0,+,*\}.
\]
In the realizing table $u$ will mean that a count $a$ is zero, strictly between zero and $h$,
or equal to $h$. The flag $v$ will mean that a count $z$ is zero, positive even, or odd,
respectively. The auxiliary request $T$ is never an output. Each step requests a data type and
$T$. It leaves all flags unchanged except the one specified below. Use all choices of the
unchanged flags.
\begin{enumerate}
\item $A_x$ changes $u$ by one of $0\to I$, $I\to I$, $I\to E$. This excludes one-letter complete strings.
\item $H$ changes $v$ from $+$ to $*$. The step $J_\rho$ changes $*$ to $0$ for a first record,
and to $+$ for a subsequent record. The record $\rho$ is specified below.
\end{enumerate}
A branch letter $M$ has one control per track. On that track its requests and output are as follows.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Control & Selected input & Other input & Output\\
\midrule
Idle & $(E,0)$ & $(E,0)$ & $(0,0)$\\
Active, unfinished & $(I,0)$ & $(E,0)$ & $(I,+)$\\
Active, finished & $(0,0)$ & $(E,0)$ & $(E,+)$\\
\bottomrule
\end{tabular}
\end{center}
An active control also specifies a side (left or right) and an automaton state. In the finished
case require acceptance. An idle control has no selected side. Both sides have the same
request. All choices across tracks are independent. A \emph{raw} branch has all controls idle.

\subsection{Identities and their inverses}
For every different choice of input types, track, change and letter described above use a
separate binary operation. Impose the following identities on arbitrary vectors.
\begin{enumerate}
\item Any composition with mismatched internal type is zero. This includes every composite in a $T$ input.
\item Steps on different tracks commute. On one track each $A$ commutes with $H$ and with each
$J$. In commuting steps, retain the letter and change of each step and transport its auxiliary
variable with it. Adjust the unchanged flags to the new order. These are cubic identities. The
changes in question affect independent flags.
\item At an idle control choose either side, and at an unfinished active control use its
selected side. Consider the matched fragment consisting of an $A_x$ immediately above $M$ on
this track and an $A_y$ immediately below on that side, also on this track. The identity for a
successful test on the left child is
\begin{equation}\label{eq:compare}
 A_x\big(M(A_y(X,t),Y),u\big)
       =J_\rho\big(H(M'(X,Y),t),u\big).
\end{equation}
For a test on the right child replace $M(A_y(X,t),Y)$ by $M(X,A_y(Y,t))$. Read $(x,y)$ from
$q_0$ if idle, and from the stored state otherwise. The upper change starts at $0$ on the first
step and at $I$ thereafter. The lower change ends at $E$ on the first step and at $I$
thereafter. The two end tests are that the upper change ends at $E$ and the lower change starts
at $0$. If the tests disagree, or if both signal the end and the new state is not accepting,
set the left side to zero. Otherwise impose \eqref{eq:compare}.

The new control records the chosen side and new state, and is finished exactly when both tests
signal the end. Other controls stay unchanged. The record $\rho$ consists of the old state
(with a separate initial symbol for idle), $x,y$, the new state and the end bit. It has no side
field. Use precisely the records of these allowed local transitions. A first record means the
old control was idle.
\item For every matched fragment $J_\rho H M'$ on one track, set it to zero if it is not the
right side of an instance of \eqref{eq:compare}. The selected side is read from $M'$. For a
permitted fragment the record and the new control recover the old control and both changes.
Thus the inverse of \eqref{eq:compare} is always available on a nonzero such fragment.
\end{enumerate}
All suppressed indices on \eqref{eq:compare} are determined by the requests and the indicated
changes. For example, the new branch outputs $+$ in the second flag, $H$ changes it to $*$ and
$J_\rho$ restores the old second flag. Neither a nullary symbol nor an operation of zero leaf
cost occurs. The equations have at most four distinct variables, used once on each side of
every binomial.

\begin{lemma}[Removal of intermediate records]\label{lem:normal}
In every nonzero tree all branch vertices except possibly the highest one can be made raw by
the displayed identities, without changing their ancestry or the value. On every path, the gaps
between successive raw branches then consist of complete strings of $A$ steps on each track.
Consecutive such gaps on a path, when their three bounding branches are raw, have the same
width on each track and give an edge of $R$ on that track in the upward direction.
\end{lemma}
\begin{proof}
An auxiliary input must be a leaf. A gap is the chain of steps between a branch and its nearest
branch ancestor. Its upper end is requested with second flag zero in every track, even by an
active ancestor. Suppose a lower branch has an active control. Its output on that track has
second flag $+$. Reading up the gap, the first two steps affecting this flag must be
$H,J_\rho$, since the flag has to reach zero. Move them down to the branch using the
commutations. Rule 4 and the inverse identity remove this pair, inserting an ordinary letter
above and one on the previously selected side below. Other branches keep their controls.
Repetition terminates because each inversion deletes two recording steps. No active control can
remain below a branch ancestor. Between two raw branches no recording step is possible, since
the second flag starts at zero. The first flag must go from zero to $E$, giving a complete
string of length at least two. This argument deliberately allows an incomplete record at the
very top or an incomplete input at the bottom of the original expression.

Take the common branch of two consecutive complete gaps. Commute other tracks aside and use
\eqref{eq:compare} there. After each successful step move the records above the unprocessed
upper letters. This exposes the next pair at the branch. The end tests force simultaneous
termination, and the final state must accept. All these tests are necessary for nonvanishing.
They can be performed separately on copies of the same original expression, so overlap between
neighboring tests imposes no simultaneous scheduling assumption.
\end{proof}

\subsection{An algebra realizing a walk}
Suppose $w_0,\ldots,w_n$ is a lifted walk of common width $h$, with letters in bottom-to-top
order. Use it on all $s$ tracks. For $1\le i\le n$ let $\rho_{i,p}$ be the record of comparison
$p$ of $(w_i,\operatorname{rev}w_{i-1})$, $1\le p\le h$. In particular the record does not
depend on a side. Write $U_0=1$, $V_i=U_i+sh$, $U_{i+1}=2V_i$. Take one auxiliary vector
$\tau$, and the basis
\begin{equation}\label{eq:table}
 e(i;\mathbf a,\mathbf z),\qquad
 0\le i\le n,\quad 0\le a_j\le h,\quad 0\le z_j\le2a_j
 \quad (1\le j\le s).
\end{equation}
At $i=0$ use only $\mathbf z=0$. Degrees are $1$ for $\tau$ and
$U_i+\sum_j(a_j-z_j)$ for the indicated vectors. These are positive, since $U_i\ge2(1+sh)$ for
$i>0$. Use the flags specified by these counts. Every product is zero on a type mismatch. A nonzero step uses $\tau$ as its second
input. A data request always takes one of the displayed data vectors. On a track $j$ the nonzero steps are as follows.
\begin{itemize}
\item $A$ increases $a_j$ by one, with the correct flag change and the letter of $w_i$ at the new position.
\item $H$ decreases positive even $z_j$ by one. At $z_j=2p-1$, $J$ decreases $z_j$ by one with
record $\rho_{i,p}$ and the prescribed flag change.
\end{itemize}
For a branch use two level $i-1$ vectors with zero $\mathbf z$. In each track independently
take $p_j=0$ for idle, requiring both counts $h$. For an active control the selected count must
be $h-p_j$ for $1\le p_j\le h$, and the other count must be $h$. Require the actual state after
$p_j$ pairs, with the finished flag exactly at $h$. The output is $e(i;\mathbf p,2\mathbf p)$.
All unlisted products are zero.

\begin{lemma}[Walk model]\label{lem:table}
These tables satisfy the list. The subalgebra generated by $g=\tau+e(0;\mathbf0,\mathbf0)$ has
length $V_n\ge2^n$ and dimension at most
\[
                   1+(h+1)^s+n(h+1)^{2s}.
\]
\end{lemma}
\begin{proof}
Each nonzero product adds degrees. Commutations hold with their zero cases since an $A$ step
reads only its new letter position and a recording step reads only its pending count.
Increasing $a_j$ and decreasing $z_j$ both preserve $z_j\le2a_j$.

For a nonzero left side of \eqref{eq:compare}, let the old number of compared pairs be $p$. The
upper step reads position $p+1$ of $w_i$ and the lower one reads position $h-p$ of $w_{i-1}$.
Hence the end tests agree and the transition is precisely the next transition of the walk
comparison. On the right the selected input count is one less, the new comparison count is
$p+1$, and $H,J$ decrease $2(p+1)$ to $2p$. Both sides have the same output.

Conversely a nonzero right side reads the actual record at that position. This recovers both
letters and the preceding state, hence the nonzero left side. It also proves all inverse zero
tests. The argument is unchanged when other tracks select different sides. In particular no
memory of the chosen side is needed in the output vector.

Starting with $g$, the first $A$ isolates the data and auxiliary summands. Write all $s$
strings of level zero, then at each level apply the idle branch to two copies of the preceding
complete vector and write the new strings. This reaches degree $V_n$, the largest degree in the
positively graded table. The degree-one generator cannot attain it earlier. The number of
choices per track for $i>0$ is $\sum_{a=0}^h(2a+1)=(h+1)^2$, proving the count.
\end{proof}

\subsection{Testing intermediate values}\label{sec:bands}
A context is an expression with one hole. Pairing trees and contexts gives the familiar
Hankel matrix of a tree series \cite{KMW}. Here we need explicit minors at specified
weights. To separate a family of subtrees, we construct a
context for each that restores a given nonzero evaluation on that subtree and gives zero on
every other one. Applying a linear functional which detects the restored evaluation gives a
diagonal matrix. This also works if the given expression is only part of a larger one, by
retaining the larger context in every test.

The following argument permits terminal data inputs of arbitrary positive integer weights. All
markers have weight one. Weight is additive, so it can mean the number of original leaves
before some subtrees were treated as inputs. Only the unit weight of the markers will matter in
moving the cut.
In a nonzero tree in the form of Lemma~\ref{lem:normal}, take four successive raw branches on a
path, denoted from the top down by $B_0,B_1,B_2,B_3$. On each track $j$ the three intervening
gaps have a common width $h_j$. Put $w=\sum_j h_j$ and let $b$ be the weight of the subtree at
$B_1$.

\begin{lemma}[Local rank from a neighboring gap]\label{lem:rank}
There are $\prod_j(h_j+1)^2$ subtrees obtainable by the identities, of weights in $[b-w,b+w]$,
with diagonal context tests. Each contains at least three inputs and has a branch above it.
\end{lemma}
\begin{proof}
For each track independently choose $0\le a_j\le h_j$ and $0\le z_j\le 2a_j$. Put
\[
             p_j=\lceil z_j/2\rceil,\qquad e_j=2p_j-z_j\in\{0,1\}.
\]
Make $p_j$ comparisons at $B_1$ on the side toward $B_2$. Arrange the steps \emph{above} the
resulting branch, from the branch upwards, in the following order on that track:
\begin{enumerate}
\item $a_j-p_j$ of the remaining upper letters in order, then the first $H$ of the pending records if $e_j=1$.
\item The remaining recording steps, then the remaining $h_j-a_j$ upper letters.
\end{enumerate}
Indeed after $p_j$ comparisons the records occur from the inside out in reverse order of
comparison, each as $H$ followed by $J$. The commutations give the displayed order without
changing the order within either string. Group the first portions of all tracks inside and the
second portions outside. Cut immediately after the first portions. The inner value is the row,
and the rest of the original tree is its testing context. Its weight is
\[
 b+\sum_j\big(-p_j+(a_j-p_j)+e_j\big)=b+\sum_j(a_j-z_j).
\]
Even the smallest such row contains the branch and the unremoved subtree at $B_2$.

Test the row for $(\mathbf a',\mathbf z')$ in the context for $(\mathbf a,\mathbf z)$. Suppose
the resulting value is nonzero. The flags at the join force $e'_j=e_j$ on every track, since
odd pending counts have their own flag. The branches $B_0,B_2,B_3$ are still raw. By the
inverse procedure of Lemma~\ref{lem:normal}, the $z_j+e'_j=2p_j$ recording steps on track $j$
must undo exactly $p_j$ comparisons. Each inversion uses the side towards $B_2$, since the side
persists until the control becomes idle, after which no further inversion is possible. The
restored gap from $B_1$ to $B_2$ has width
\[
                         h_j-p'_j+p_j .
\]
The gap from $B_2$ to $B_3$ has never changed. Comparing at $B_2$ proves $p'_j=p_j$, and thus
$z'_j=z_j$. The restored gap from $B_0$ to $B_1$ now has width
\[
              (h_j-a_j)+(a'_j-p'_j)+p_j=h_j+a'_j-a_j .
\]
Comparison at $B_1$ gives $a'_j=a_j$. This proves that every off-diagonal test is zero. The
diagonal tests give the original nonzero value. The contexts are linear in the row, so all rows
are independent. The tests separate even rows of equal weight.
\end{proof}

For instance, at width two on both tracks a track contributes $1+3+5=9$ choices. A single
interval yields $81$ rows although it contains only nine possible weights. For $a=1$ on one
track the three cuts have $z=0,1,2$. They correspond to writing one letter, cutting after the
first recording step, and cutting just before that step. This is why distinguishing coincident
weights by contexts is necessary.

The third, untouched gap is essential in this test. Comparing the two modified gaps only to
each other would not by itself determine their original widths. Also, the odd values of $z_j$
represent actual cuts between $H$ and $J$. Counting completed comparisons alone
would retain just $\sum_{a=0}^h(a+1)=(h+1)(h+2)/2$ rows per track, asymptotically
half the required number.

\section{Checking a certificate without adding branches}\label{sec:verify}
The vertex condition must hold in an arbitrary nonzero tree, including one supplied halfway
through the verification. We implement the computation by length-preserving equations on
consecutive pairs of letters. The extra states for these equations will cost $O(h^3)$
dimensions per level, compared with order $h^4$ for the two tracks.

Here and below a synchronous partial injection on words is a length-preserving partial
one-to-one function whose graph is recognized on pairs of words by a finite automaton. The
inverse is also synchronous. There are three scales here. The machine does $o(h)$ work on a valid large input.
Preparing the width and recording this work takes $O(h)$ synchronous transitions.
Implementing each transition by adjacent pairs then takes $O(h)$ local moves.

\subsection{A reversible test with two-letter rules}
Fix a finite input alphabet. A test on a string of length $h\ge2$ has a configuration of $h$
cells with a fixed number of finite tracks, including the immutable input. It has the following
properties.
\begin{enumerate}
\item The initial configuration is obtained cell by cell from the input and the first and last
position indicators. It has time zero. Legal configurations form a regular language. Time takes
integer values from $0$ to $Ch$ for a fixed integer $C$, and zero time is identified at the
first cell. The only legal time-zero configurations are initial.
\item The step $U$ is a synchronous partial injection on legal configurations increasing time
by one. Its domain consists of the legal running configurations. Its range is contained in the
positive-time configurations. At the first cell of a legal configuration the status is running,
accepting or rejecting. Each run from an initial configuration halts.
\end{enumerate}
One may use unary initial segments on $C$ tracks for time. The zero indicator is then just the
absence of a mark at the first position on all those tracks. The test accepts an input if the
run from that input accepts. The step can have a finite description of arbitrary size
independent of $h$.

\begin{lemma}[Bounded work]\label{lem:work}
The vertex tests of Theorem~\ref{th:transfer} can be put in this form. A cutoff rejects
overruns, with a finite set of short lengths handled separately. They can be run on the
represented word in either orientation.
\end{lemma}
\begin{proof}
Use a fixed initial control and put every head at the first physical cell, independently
of the orientation bits. Thus initialization is cellwise even if the two ends disagree.
A preliminary synchronous step retains the input and stamps a start bit on a separate
track. Reject nonconstant orientation bits. Otherwise handle the finitely many exceptional
widths by their full acceptance tables, and check the regular condition at the remaining
widths. On success at a nonexceptional width set the input head at the last cell for
reverse orientation, reflecting all its subsequent moves. On all other tracks keep the
prescribed initial heads. This step is injective since the retained input determines the
entire time-zero configuration. Its graph is regular, including the two possible head
positions at the ends. No cell needs to know the global outcome at time zero.

Use two further unary clocks of $h$ cells in sequence. In the first
$h$ transitions monotonically extend the first initial segment, incrementing an initially zero
binary register on each step. Mark the highest significant bit by a regular check when the
count is complete. This computes $h$ reversibly since the length of the segment and the
register both have unique predecessors. A synchronous scan verifies the increment. Starting
work with that register as read-only input, simulate at most $h$ machine steps. Keep one fresh
history cell per step on another track, recording the previous finite control, old scanned
symbols and head moves.

For each tape, a new head and its signed move identify the old position. The old symbol and
control then restore the predecessor. This is the history method of reversible computation
\cite{Bennett}. There is room for the history since the records have fixed size and the second
clock also locates the next record. All these updates admit a synchronous check using a fixed
transition, finitely many marked positions and single-cell displacements. A finite automaton
can check the additional regular condition.

Here are details ensuring a partial injection on the whole declared domain. Phase, head format,
initial segments, unused blank history, unique control at the first cell and canonical time
zero are regular tests. At the end of width counting use a designated work control with the
initial work heads and blank history, separating this checkpoint from all positive work times.
Do not erase any work information on halting. Record failure of the regular input condition at
the target of the preliminary step. During counting, every track other than the clock and
counter is either prescribed or copied unchanged, with the work heads in their prescribed
initial positions. Require halting or rejection at the work bound. Reject a would-be illegal
tape move or overflow at its source.

The status at the first cell can be required to equal this classification by a regular test,
since these failure conditions are regular. A target status is determined by its other tracks.
In the final counting transition the position of the highest bit is determined by the count,
and the previous register carries no such mark. The cutoff applies even to an arbitrary
counting configuration about to overflow, so no wraparound transition is needed. No two legal sources of a work step have the
same image by the history record, and the clocks separate width, initialization and work times.
In particular a positive-time configuration unrelated to any genuine input cannot
introduce a second predecessor at a phase change. For large widths the $o(h)$ work
bound ensures that neither the $h$ history cells nor the available tape space run out
on a genuine input. Tapes can be taken one-sided, with a fixed number of tracks for
each simulated tape. Thus the resulting synchronous
partial injection and initial contents have the required properties.
\end{proof}

\begin{lemma}[Local verification]\label{lem:sweep}
For such a test one can effectively add a finite alphabet of private cells and rules between
adjacent pairs of cells, preserving the number and order of the positions. Each rule is an
equality of two pairs or sets a pair to zero. The ordinary string has a first cell, zero or
more interior cells and a last cell. Only its last two adjacent cells can start a verification.
The following properties hold.
\begin{enumerate}
\item A rejected ordinary string rewrites to zero. A complete private string with the
prescribed two external boundaries, if nonzero, can be restored to an ordinary string.
\item For an accepted ordinary input the connected component under the equalities on complete
strings contains just that one ordinary string, has $O(h^2)$ strings in all, and contains no
occurrence of a zero pair.
\item A partially entered verification consists of an ordinary prefix, a cursor and a
private suffix. The suffix is initialized on genuine entry. Whatever precedes the cursor,
the conversion can be undone toward the right boundary, or gives zero. After full entry all internal joins are private. No rule
requires access to the context outside the tested string.
\end{enumerate}
The bounds and rules are uniform in the input string.
\end{lemma}

\begin{proof}
We describe the construction in terms of partial bijections on cells. Encode the working
alphabet by bit tracks, allowing unused codes to fail validity checks. A pass moves a cursor in
one direction across the cells. It applies a fixed partial bijection at a site or on two
neighboring sites, retaining the information needed for the inverse. A failed forward or
inverse test sets the corresponding local pair to zero. In particular a test which keeps the
cell unchanged on an allowed subset and kills its complement is available in either direction.
We specify below how to avoid killing a correct string at a turn.

\smallskip
\noindent\emph{Computing a synchronous function.}
Let $F$ be any partial function given by a synchronous automaton. Using clean temporary tracks,
we can change a separate target track $z$ to $z\mathbin{\oplus} F(x)$ without changing $x$ and
return the temporary tracks to zero. Here $\oplus$ means coordinatewise bit addition modulo
two. On an input outside the domain the procedure reaches a zero test. To see this, let $P_i$
be the set of possible automaton states after the first $i$ input symbols, allowing every
output, and $S_i$ the set from which the remaining input after position $i$ admits an accepting
completion. The boundary sets $P_0,S_h$ are fixed. At site $i$ store $P_{i-1}$ and $S_i$ in
two registers. Write $P_0$ at the first site. At each pair $(i,i+1)$ add the subset
update of $(P_{i-1},x_i)$ by $\oplus$ into the fresh register at $i+1$. This is
invertible even for a many-to-one update, since its arguments are retained. Test
acceptance of the projection at the far end using $P_{h-1}$ and $x_h$. In the reverse
direction start with $S_h$ and write $S_{i-1}$ at $i-1$ using $(x_i,S_i)$ for $i>1$.
Thus each of these calculations uses just one adjacent pair. At position $i$ the
output letter is the unique letter $v$ admitting a transition
\[
           p\xrightarrow{(x_i,v)}q,\qquad p\in P_{i-1},\quad q\in S_i .
\]
Existence follows from a complete run and two different letters would give two output words.
Add this letter into the target, then undo the subset calculations. All registers are finite,
with costs independent of $h$. The input track may be a tuple of tracks.

\smallskip
\noindent\emph{A step between checkpoints.}
A checkpoint is a configuration with cursor at the first cell and all auxiliary registers
blank. Use the preceding construction to add $U(x)$ into a blank second bank, then add $U^{-1}$
of the second bank into the first. Exchange the banks. On valid running input this takes
$(x,0)$ to $(U(x),0)$. Include a pass testing all auxiliary blanks at each end, on the side
with the actual checkpoint, before any use of the auxiliary registers in that direction. A
regular condition on a bank can be tested with the same reversible subset procedure and its
undoing. In particular test the domain at the source and the range at the destination. These
are regular by projection. All the work is a fixed number of passes. With fresh registers in
either direction the composite is the specified partial bijection.

An inverse run can succeed only for a point in the image. The immutable letters are retained
throughout, with working banks just for the variable part of a configuration.

\smallskip
\noindent\emph{Local implementation and boundaries.}
Here are details of how to translate the passes into pair rules. There are distinct pass labels
for each stage, including return passes that do no work. Within a pass the left part of the
string, the unique cursor, and the right part have three distinct forms. Equivalently the
internal seams to the left of the cursor have one private type and the seams to its right
another.

A cursor changes the first type to the second. The first and last cells carry the external
boundary on the appropriate side. A first cell can be a left cell or the cursor, a last cell a
right cell or the cursor. Thus a complete string has exactly one cursor. For a move to the
right, with $a,b$ denoting all the contents at the two positions, the scheme is
\[
                [a]\,b_{\rm R}=a'_{\rm L}\,[b'],
                         \qquad (a',b')=g(a,b).
\]
Use reflected pairs to move left. Take every entry of the partial bijection $g$, killing pairs
outside the domain on the source side and outside the image on the destination side. Boundary
indicators stay in their original positions. A one-cell computation uses the adjoining cell
unchanged. In particular the update using a previously computed neighbor can be performed on
arrival from that neighbor, keeping the neighbor. At an end, use the adjacent pair for a turn
or for a gate at the endpoint. The unused cell is retained. Use a distinct cursor label between
successive endpoint operations.

For clarity about changing pass labels, a sweep from left to right converts a right region of
label $i$ to a left region of label $i+1$ one cell at a time. At the right turn this converted
region is the unprocessed region for the reverse sweep. Its label is unchanged at that turn.
The next sweep gives the cells it leaves behind a fresh label. A checkpoint has a common
right-region label, with its cursor at the first cell. The last sweep into it writes this
label. Empty travel passes permit all interfaces to be at the designated end. Use distinct
region labels away from these specified interfaces, with a region between turns serving as the
processed region of one pass and the unprocessed region of the next. The two seam types at a
moving cursor are therefore always different. One may use a pair rule at a boundary to change
the cursor alone. A zero for a failed move is imposed only at the pair in the indicated cursor
stage and direction, with the specified boundary indicators. Only the first cell admits a checkpoint label, and a turn or endpoint gate is
available only at its assigned end. Within each pass allow only the departure, interior
and arrival variants of its cursor, each with its assigned predecessor and successor
sides. These restrictions are built into the alphabet and the two seam types. At any
fixed stage and direction impose zeros on the complement of the \emph{union} of its
permitted cases. This avoids a zero from one instruction killing a valid alternative.

At a checkpoint use the first cell to select the instructions. For a running status begin a
step, for a rejecting status impose zero, and for an accepting status supply no forward move.
In the reverse direction positive time requires the inverse step and zero time requires the
inverse initialization. The selectors are disjoint within each direction. Impose a zero on an invalid
selector. Successful halting is an allowed case with no forward instruction, so
the absence of a forward step there imposes no zero. The entry to a step and the return to a checkpoint are guarded by the corresponding
selectors on the checkpoint side. A positive-time candidate reversing a step must pass the
clean-bank and range tests, even if it had an accepting status. A zero-time candidate must have
exactly the initialized contents to undo initialization. Thus no global assumption of legality
of an arbitrary checkpoint is being made.

To enter from ordinary cells, replace the last two letters by an initialization cursor at the
penultimate letter and an initialized last cell. Move this cursor to the left, converting the
ordinary prefix one letter at a time. Each move uses the same immutable letter in the
initialized content. The inverse restores the processed letters in reverse order, with a zero
for a wrong initialization. At the first cell change to the initial checkpoint, using the right
neighbor unchanged. Reserve the conversion stages for this operation and its inverse. The
initialization cursor is distinguished from all working cursors and cannot occur
at the last cell. Its left seam is the ordinary
prefix seam, or the external start at the first position. Its right region uses the checkpoint
region label. This permits an inverse entry attempt from a checkpoint with arbitrary later
contents.

In each reverse conversion rule check the released cell for the exact initialized work and time
tracks for its immutable letter. Kill every incorrect pair, checking both remaining cells on
final exit. During forward entry only initialized letters are introduced. For $h=2$ the entry
already places the cursor at the first cell and the inverse exit uses that same pair. Every
complete private portion with an ordinary prefix seam can thus be undone from the cursor to the
right, without reading anything earlier.

Every complete working string can now be followed backwards through a bounded number of sweeps
to a checkpoint or a zero, since a cursor can traverse the string only once per pass. A
successful backward step between checkpoints decreases actual legal time, by the range and
blank tests. At time zero one recovers the ordinary input or meets a zero. From an accepted
ordinary input there is at most one forward and one backward move at every intermediate string.
The predecessor of an initial checkpoint is precisely the conversion and an accepting
checkpoint has no successor. The component therefore consists of the conversion and the
accepting run, with $O(h)$ steps each costing $O(h)$ moves. No inverse zero occurs on that
path, since every local gate there has its indicated preimage. This proves the lemma.
\end{proof}

\subsection{The additional identities}\label{sec:insert}
We apply the test to the represented word. A seam between successive cells specifies the output
type of the earlier step and the first request of the later one. The ordinary cells here are a
particular subset of the writing steps in Section~\ref{sec:sync}.
On track $j$ use the $A$-steps with all other flags $(0,0)$ and second flag zero on $j$. The
three changes $0\to I$, $I\to I$ and $I\to E$ supply the ordinary first, interior and last
cells of Lemma~\ref{lem:sweep}. Add the private cell symbols of that lemma as steps with marker
request $T$. Each new internal seam has a private type, distinct also between tracks, with
precisely the region identifications of the sweep construction. The external start has all
flags $(0,0)$, the external end has just track $j$ at $(E,0)$, and the ordinary prefix seam has
just track $j$ at $(I,0)$. Use all mismatch zeros. A pair rule $ab=a'b'$ in reading order means
\[
             b(a(X,t),u)=b'(a'(X,t),u)
\]
with the zero version defined in the same way. No commutations involving new cells are added.

Add one more product $\nu$ to allow an initial chain. For every previous product $\mu$ and
every product $\xi$ including $\nu$, impose
\[
           \nu(\mu(x,y),z)=0,\qquad \nu(x,\xi(y,z))=0 .
\]
Set every insertion of $\nu$ in a marker position to zero. The symbol $\nu$ has only these
special zero rules. An entire such chain acts as an untyped terminal input elsewhere, including
in a private position. Denote the resulting list by $\mathcal R_4$. In the cubic variant below
the same rules for $\nu$ apply to all additional symbols as well.

\subsection{Extending the table}
Fix a walk of $n$ edges through accepted words of width $h$. Use the same lifted walk on each
track in the table of Lemma~\ref{lem:table}, including level zero. At each level $i$ on each
track $j$ let $\mathcal O$ be the component of its chosen complete string under the local pair
equalities of Lemma~\ref{lem:sweep}. We describe the extension explicitly to verify the
equations on arbitrary basis inputs.

For a prefix $p$ of a string in $\mathcal O$ its set of continuations is
\[
                    R_p=\{z:pz\in\mathcal O\}.
\]
For a private seam take one vector per distinct nonempty $R_p$, keeping the level, track,
prefix length and seam as indices. Give it degree $U_i+|p|$. At the empty prefix use the old
vector with all counts zero at level $i$. At an ordinary internal seam of prefix length $a$ use
the old vector with $a_j=a$, all other counts zero, and at the complete end use this
description with $a=h$. This is consistent. Before private conversion the ordinary prefix is
uniquely the corresponding prefix of the chosen lifted word, even during partial entry. After
full conversion there is no ordinary internal seam. The sole complete ordinary word is the
original one. Every complete string has the same empty continuation.

A cell $x$ with marker $\tau$ moves from the state of $p$ to that of $px$, with
zero for a missing continuation. This is well-defined because $R_{px}=\{z:xz\in R_p\}$.

The ordinary steps on the indicated seams already have precisely these transitions for ordinary
cells. In particular a data basis vector of the requested ordinary type has all irrelevant
counts zero and second counts zero, and is the indicated prefix vector for its own level and
position. The empty prefix shared between tracks uses operations indexed by the chosen track.
All other new products are zero.

For any pair equality and any prefix state, appending the two sides gives identical sets of
continuations, since the component is closed under substitution of that pair in either
direction. The external seam and prefix length agree. If the resulting seam is private, the two
outputs are consequently the same new basis vector. At an ordinary seam both give the same old
basis vector. Zero pairs have no continuation. Hence the two-step evaluations agree, including
the cases where one attempt fails before the second cell. This argument also covers the first
conversion pair on old inputs. An input of a different type or a marker other than $\tau$ gives
zero on both sides. The old operations ignore new private vectors, so all old equations hold on
the enlarged table. New outputs at the external end are old data vectors of the specified type.
They can never provide a marker or a predecessor of a bottom chain.

There are at most $h+1$ prefixes of each complete string. Thus Lemma~\ref{lem:sweep} gives
$O(h^3)$ extra vectors per level and track.

For any integer $a_0\ge0$ put $u_{a_0}=e(0;\mathbf0,\mathbf0)$ and introduce $a_0$ new vectors
$u_0,\ldots,u_{a_0-1}$. Set
\[
    \nu(u_j,\tau)=u_{j+1}\quad(0\le j<a_0),\qquad
    U_0=a_0+1,\quad U_{i+1}=2(U_i+sh).
\]
All other products involving the new vectors and all unlisted values of $\nu$ vanish. No old
operation produces an input to the chain, and its outputs cannot supply a marker. Give $u_j$
degree $j+1$. The degree formulas of Section~\ref{sec:sync} with the new $U_i$ still make every
product additive. From $u_0+\tau$ one reaches the final complete vector in degree at least
$(a_0+1)2^n$. Positive grading prevents its occurrence in the span of shorter words. Thus for a
walk of $n$ edges the generated subalgebra has
\begin{equation}\label{eq:long}
 L\ge(a_0+1)2^n,\qquad
 \dim A\le a_0+n(h+1)^4+O((n+1)(h+1)^3).
\end{equation}

\section{How many dimensions does a walk require?}\label{sec:bounds}

\subsection{Changing all identities to degree three}

For the cubic construction we change only the quartic comparison rules in $\mathcal R_4$. The
one-product construction in Section~\ref{sec:one-product} will start again from $\mathcal R_4$.
The distinction is important for the numerical cost.

Keep the old symbols, type mismatch equations and step commutations. Replace the quartic rules
as follows. All new symbols are bilinear and the new types below are pairwise distinct and
separate from the old types. Impose all type mismatch zeros for the enlarged alphabet.

Index by $D$ the lower two operations $M(A_y(X,t),Y)$ or $M(X,A_y(Y,t))$ of a potential forward
test. Include the track, side and all product indices. Write this expression as $D(X,Y,t)$.
Give a new operation $C_D(X,Y)$ a private output type $U_D$ and the requests of $X,Y$.
Introduce $R_D$ with requests $U_D,T$ and the old output type of $M$. Impose
\[
                   D(X,Y,t)=R_D(C_D(X,Y),t).
\]
Independently index by $Q$ every matched same-track pair $J_\rho H$, including its full types,
and write $Q(W,t,u)=J_\rho(H(W,t),u)$. Introduce $F_Q(W,t)$ with private output $V_Q$ and $G_Q$
with requests $V_Q,T$ and the old output of $Q$. Impose
\[
                   Q(W,t,u)=G_Q(F_Q(W,t),u).
\]
Here and below a private symbol acting with a marker has request $T$ in the marker position.

For every forward test of $A_x$ above $D$, impose $A_x(R_D(Z,t),u)=0$ if the test fails. If
allowed, it specifies $Q$ and $M'$ uniquely. Introduce $E_{D,x}$ with requests $U_D,T$ and
output $V_Q$. The subscript $x$ here includes the full upper letter. Impose
\begin{align*}
       A_x(R_D(Z,t),u)&=G_Q(E_{D,x}(Z,t),u),\\
       E_{D,x}(C_D(X,Y),t)&=F_Q(M'(X,Y),t).
\end{align*}
For each inverse zero test in rule 4 impose $F_Q(M'(X,Y),t)=0$. This completes the list.
Substitution and the displayed equations give both the old quartic forward identities and all
inverse zeros on arbitrary vectors.
Call this list $\mathcal R_3$. Thus every model of $\mathcal R_3$ restricts to a model of $\mathcal R_4$.

To realize a walk with the cubic list, extend the table \eqref{eq:table}. For each $D$ create
one $U_D$ vector for each ordered pair of data basis inputs $X,Y$ for which $D(X,Y,\tau)\ne0$.
Let $C_D$ write it and $R_D$ with $\tau$ recover this old output. For each $Q$ create one $V_Q$
vector for each data basis input $W$ with $Q(W,\tau,\tau)\ne0$. Let $F_Q$ write it and $G_Q$
recover the output with $\tau$. Give these vectors the degrees of the arguments producing them,
added together. Define $E_{D,x}$ on a stored pair and $\tau$ to return $F_Q(M'(X,Y),\tau)$. All
unspecified products vanish. The last definition is consistent also on missing pairs. Indeed a
nonzero $F_Q$ output of this form would survive $G_Q$, so by the old forward identity the pair
for $D$ must be present. The same survival property proves the inverse zero tests, and the old
identities verify the other displayed equations on basis elements. The extension is positively
graded and all the old cyclic evaluations remain available.

There are $O(n(h+1)^s)$ new vectors of types $U_D$ in a walk of $n$ edges. A nonzero
branch input pair is specified by its level and the signed comparison counts, and a specified
preceding writing step has at most one predecessor. For $V_Q$ there is precisely one possible
pair of recording steps per track at each coordinate with positive even pending count on that
track. The actual record is unique. Thus the number of these vectors is exactly
\[
                 ns\,\frac{h(h+1)}{2}\,(h+1)^{2(s-1)}.
\]
In particular the dimension bound in \eqref{eq:long} holds with $2n(h+1)^4$ in place of
$n(h+1)^4$ and the same order of error, since $s=2$. The verifier and the chain need no further
changes. Their steps do not supply the private types $U_D,V_Q$. Old products, including the
verification rules, ignore inputs of these new types.

\subsection{Reduction in arbitrary models}

We will use one argument in two settings. First let $A$ be a generated model of either list of
dimension at most $N$. Let $F_i$ be the span of words of degree at most $i$ on its generating
subspace of dimension $k$, and $F_0=0$. In the associated grading $G=\bigoplus_i F_i/F_{i-1}$
the identities still hold. Indeed, when homogeneous inputs are lifted, all terms project to the
same total degree. The top occupied degree $L$ equals the length, and $G$ is generated in
degree one. A nonzero word on these generators has at most $B=N-k$ internal vertices along any
path, since the weights strictly increase and all components above degree one together have
dimension at most $B$.

Take a top word and a functional detecting its nonzero value. A row is a subtree on degree-one
inputs. Its test is a context completed to the original total weight and evaluated by the
functional. With rows of the same weight, a nonsingular matrix of tests forces at least that
many dimensions in that weight. The sum of these ranks over weights above one is at most $B$.

We record precisely what this argument uses. For a positive integer $D_*$ suppose that a scalar
function $f$ on labeled words of weight $D_*$ is nonzero somewhere and respects all
substitutions of the specified identities in contexts of this weight. The labels at the leaves
may repeat. Suppose also that
\begin{equation}\label{eq:rankbudget}
 \sum_{j=2}^{D_*}\operatorname{rank}
          \big(f(C[T])\big)_{\lvert T\rvert=j,\ \lvert C\rvert=D_*-j}\le B,
\end{equation}
where $|C|$ counts leaves outside the hole. The functional above has these properties with
$D_*=L$. Conversely, in any word detected by such an $f$, each internal vertex on a path gives
a nonzero entry for a different $j\ge2$. The path bound follows for that word and after every
value-preserving substitution. The one-product proof will use this observation with a different
$D_*$.

\begin{lemma}[Disjoint intervals of weights]\label{lem:path}
Suppose $f$ is nonzero somewhere, respects all contextual substitutions of
$\mathcal R_4$ or $\mathcal R_3$ at weight $D_*$, and satisfies \eqref{eq:rankbudget}.
There is a choice of
\begin{equation}\label{eq:mbound}
    m\ge\log D_*-\log(B+2)-O(1)
\end{equation}
disjoint intervals as in Lemma~\ref{lem:rank}. If $m>0$ they have the same widths $h_1,h_2$,
and for $h=\min(h_1,h_2)$,
\[
          m\le P(h),\qquad m(h+1)^4\le B .
\]
For the cubic list and $m>0$ the stronger bound is
\begin{equation}\label{eq:cubiccost}
 B\ \ge\ m\prod_{j=1}^2(h_j+1)^2
      \left(1+\sum_{j=1}^2\frac{h_j}{2(h_j+1)}\right).
\end{equation}
\end{lemma}
\begin{proof}
Start with a word detected by $f$. In applying the local arguments, nonvanishing
means that the \emph{completed} word has nonzero $f$-value. Every substitution used
preserves $D_*$, and a mismatched composition forces this value to vanish. We retain
any discarded outer context and every subtree set aside as an input. We pair rows
only with tests at the same row weight, so $f$ is always evaluated within its domain. Each maximal subtree rooted at $\nu$ is a
left chain of weight at most $B+1$ and can be treated as one data input. In the
contracted tree a composite means a nonterminal. A contracted chain can supply an
untyped private input but cannot supply a marker, which still has weight one.

A maximal connected private portion of a verification is a chain of steps, since each other
input must be a unit marker. If joined to composite old data below and returning to an old type
above, it either has an initialization cursor next to an ordinary prefix seam, or starts at the
external start with a full private string. Indeed the region labels on the left of a cursor and
those on its right are disjoint, including at changes of direction. A region inherited through
a turn stays on the same physical side of the cursor. No interior cell can change from a right
region to a left region in bottom-to-top reading order. The seam conditions give exactly the
cases in Lemma~\ref{lem:sweep}. In the former case undo conversion toward the end without
requiring the preceding ordinary prefix to have any particular form. In the latter case undo
the full calculation and conversion. This leaves ordinary letters or zero.

The same restoration works for a terminal input at an external seam. A private segment that
begins with an unprovided private type at a bare input can be absorbed as a terminal data atom.
It and that input weigh $O(B+1)$ by the path bound. An unfinished private chain at the root can
be discarded at an additive cost $O(B+1)$, since all its side inputs are markers. We retain it
as an outer context. A terminal chain supplying a missing private input is absorbed with the
private fragment, still at cost $O(B+1)$. Distinct private families cannot enter one another
across a private seam.

For $\mathcal R_3$ we must also remove the intermediate operations of the cubic construction.
An $R_D$ over a composite private input has to be over $C_D$ and expands into $D$. A $G_Q$ over
a composite private input has to be over $F_Q$ or a corresponding $E_{D,x}$, and expands
respectively into $Q$ or $A_x R_D$. The number of private operations strictly decreases at each
such expansion. When the private input is a terminal input, the whole $R_D$ or $G_Q$ expression
is just a data atom of weight $O(B+1)$. A composite marker is impossible.

A word with a private output of the cubic construction at its root has at most two data subtrees and at most a bounded
number of other leaves, since its root is $C_D,F_Q$ or $E_{D,x}$ and a composite $U_D$ input to
$E_{D,x}$ is necessarily a $C_D$.
In particular, under either list we have a comparison expression of weight at least
$D_*/2-O(B+1)$ with terminal data inputs of weight $O(B+1)$ and markers of weight one, unless
$D_*=O(B+1)$. The latter case allows $m=0$.

Apply Lemma~\ref{lem:normal}. For any gap between raw branches, move one track to the start of
the gap by commuting steps. At the start all other flags are $(0,0)$, and its complete string
is subject to the test in Section~\ref{sec:insert}. A rejection would kill the word. Testing
each track separately therefore shows that all its complete gaps pass $V$ whenever their
represented vertices occur in comparisons.

Descend along the continuing input of each step and the heavier child at each branch. Ignore
the first branch, which can have active controls. Every chain of steps contributes at most $B$
markers. If $D_* /(B+2)$ is large, the first remaining branch consequently has weight at least
$D_*/4-O(B+1)$. The last branch has weight $O(B+1)$ since its heavier child has only steps
above a terminal input. Consecutive raw weights decrease and satisfy $b'\ge b/2-B$. If there
are fewer than four raw branches these estimates already imply $D_*=O(B+1)$.

The track widths are constant along this chain by adjacent comparisons. Put $w=h_1+h_2\le B$.
Starting with the first raw weight $b$, select the first later weight strictly below $b-2w$,
then repeat. The next selection is at least $b/2-w-B$. Thus the selected weights after addition
of $4(B+2)$ drop by a factor at most two. The last selection has size $O(B+1)$, since it is
within $2w$ of the last branch. The number selected satisfies \eqref{eq:mbound} even after
dropping at most three that lack a raw predecessor or two raw successors. The intervals
$[b-w,b+w]$ are disjoint by construction. The selected centres need not be consecutive.
If the chain has $r$ raw branches, the $r-1$ gaps give $r-2$ consecutive edges on
each track, whereas at most $r-3$ centres remain. Taking the narrower track gives
$m\le P(h)$. Applying the diagonal tests of Lemma~\ref{lem:rank} within
each weight proves the second bound by \eqref{eq:rankbudget}.

Finally, in each interval of Lemma~\ref{lem:rank} take, in addition to the old rows, one
private row for each track where $z_j$ is odd. By interchanging different tracks, place the $H$
of that track last in the old row and its next $J$ first in the context. Replace that $H$ by
$F_Q$ and the $J$ by $G_Q$. The completed evaluation is unchanged. A private test kills old
rows and rows of different private types by mismatch, and conversely the old tests begin with
old products. Indeed these rows are composite and there is a branch still above them. Within a
fixed $V_Q$ the test is exactly the old pairing by $G_QF_Q=J_\rho H$, so it separates the
indices by Lemma~\ref{lem:rank}. No degree changes.
The additional number per interval for track $j$ is $h_j(h_j+1)/2$ times the number of choices
on the other track, by counting the odd $z_j$. This gives \eqref{eq:cubiccost}.
\end{proof}

\subsection{Converting dimension counts to the two estimates}\label{sec:finish}
Here is a common final step for both constructions. Suppose first that a walk of $n$ edges of
width $h$ and an initial chain with $a_0$ extra vectors can be realized from one generator with
\begin{align}
 L&\ge (a_0+1)2^n,\nonumber\\
 \dim A&\le \gamma n(h+1)^4 + K_0\big((n+1)(h+1)^3+a_0+1\big).\label{eq:cost}
\end{align}
Use a maximizing width at $B/C$ and $n=\lfloor E(B/C)\rfloor$. If $n\ge1$, then $n(h+1)^4\le
B/C$. Take $a_0=\lfloor B/(4K_0)\rfloor$, increasing $K_0$ to at least one. For large $C$ this
fits in $B+1$ dimensions. For $n=0$ the initial chain alone gives length of order $B+1$ at cost
$O(a_0+1)$, using an appropriately small multiple of $B$ for $a_0$. Add $k-1$ annihilator
generators by direct sum. This proves the lower estimate in \eqref{eq:transfer}, with a larger
constant covering the finitely many small budgets.

For the sharp lower estimate take $a_0=0$, maximize at $(1-\varepsilon)B/\gamma$ and again take
the integer part of the envelope. Both $n$ and $h$ tend to infinity, since each fixed width has
bounded walks. The error in \eqref{eq:cost} is lower order, so this fits for large $B$. Use
$E((1-\varepsilon)X)\ge(1-\varepsilon)E(X)$ and then let $\varepsilon$ decrease to zero.

For the upper bounds suppose $L=O(D_*)$, with \eqref{eq:mbound}, $m\le P(h)$ and $B\ge
m(h+1)^4$ when $m>0$. This gives $L=O((B+2)2^{E(B)})$ including $m=0$. Suppose in addition that
along sequences with $m\to\infty$,
\[
             B\ge(\gamma-o(1))m(h+1)^4.
\]
Then $m\le(1+o(1))E(B/\gamma)$ by the scaling inequality for $E$. Bounded $m$ gives $\log
L=O(\log(B+2))$. Thus \eqref{eq:sharptransfer} follows when the envelope dominates $\log B$.
The estimates are uniform in $k$. Maximizing over $k$ uses monotonicity of the bounds in $B$
and the lower construction at $k=1$.

For the cubic list, \eqref{eq:cost} was proved above and \eqref{eq:cubiccost} supplies
$\gamma=2$ since $m\to\infty$ forces both widths to tend to infinity. This proves the cubic
assertion of Theorem~\ref{th:transfer}.
\section{Retaining the leading coefficient with one product}\label{sec:one-product}

We encode $\mathcal R_4$ directly. A comparison marker is already an ordinary input. The
encoding adds a second kind of input, called padding. Both contribute to length. We need
matching estimates on the intermediate dimensions, since a constant rescaling of the budget
would change the coefficient in \eqref{eq:sharp}.

\subsection{The code and its identities}
Distinguish four roles for the original steps in Section~\ref{sec:sync}. A role specifies a
track and either writing ($A$) or recording ($H,J$). Use the four two-bit strings as
identifiers $r_i$ of these roles. Assign an arbitrary identifier to every other symbol. For
each product $\mu_i$ choose a distinct binary string $v_i$ of length $b$, starting with zero
for the original steps and with one for \emph{all} other products, including the new private
verification cells. The ordinary cells reused in verification keep their original step codes.
Put
\begin{equation}\label{eq:codes}
        u=b+4,\qquad w_i=0^{u+1}1\,r_i v_i r_i\,1,
          \qquad H_0=2b+11 .
\end{equation}
All words have length $H_0$. No nonempty proper suffix of a word is a prefix of any word. Short
suffixes end in one and longer matches would require a second run of $u+1$ zeros. This
elementary non-overlap property is familiar in coding theory \cite{Blackburn}.

Write juxtaposition for the single product. Define $C_i(x,y;t_1,\ldots,t_{H_0})$ by starting
with $xy$ and, reading $w_i$ from left to right, replacing the current expression $u$ by $ut_j$
for bit zero and $t_j u$ for bit one. Call the $t_j$ the padding variables. They are ordinary
inputs of cost one. No value is designated for them in the identities.

Use the states $V,T$ and $P_p$ for each distinct proper prefix $p$ of a code word, including
the empty prefix $\epsilon$. Allow a leaf to carry any state. The allowed ordered transitions
are exactly
\begin{align*}
 (V,V)&\longrightarrow P_\epsilon,\\
 (P_p,T)&\longrightarrow Q(p0),\qquad
 (T,P_p)\longrightarrow Q(p1),
\end{align*}
where $Q(u)$ is $P_u$ for a proper prefix, $V$ for a complete code word, and undefined
otherwise. A tree is \emph{legal} if it admits a labeling by these transitions. No internal
vertex can have state $T$. In particular a transition consuming a $T$ uses a leaf on that side.

\begin{lemma}[Synchronization and finite forbidden patterns]\label{lem:one-sync}
In a legal labeling of $C_i$ with arbitrary trees substituted for its variables, the initial
product $xy$ must use $(V,V)$, all $H_0$ subsequent transitions must consume $T$ on the
specified sides, and the result has state $V$.

Put $D=2H_0+2$, with height counted in edges. Every legal tree of height at least $D$ has a
unique possible root state, determined by its truncation at depth $D$. A tree is legal if and
only if it contains no substitution instance of an illegal tree of height at most $D+1$.
\end{lemma}
\begin{proof}
Follow the internal trunk strictly above $xy$. It never has state $T$. Thus at a step consuming
$T$, the bit of the transition agrees with the prescribed orientation. Suppose the first
$(V,V)$ transition on this part of the trunk is at step $j$. If $j>1$, the preceding $j-1$ bits
are a nonempty proper prefix of $w_i$ completing some code word, contradicting non-overlap. If
$j=1$, the remaining $H_0-1$ bits would be a proper suffix of $w_i$ forming a code prefix,
again impossible. Thus no such transition occurs. The only starting state admitting $H_0$
consecutive padding steps is $P_\epsilon$, which can only have been produced by $(V,V)$.

In a tree of height at least $D$, fix a root-to-depth-$D$ path and read upwards from its vertex
at depth $D-1$. This vertex is internal. Each step on the remaining $2H_0+1$ edges either forms
a pair $(V,V)$ or consumes a $T$ off the path. Pair steps occur with period $H_0+1$, with
exactly $H_0$ padding steps between them. Whatever the starting phase, this segment contains a
complete run of $H_0$ padding steps. Together with the pair immediately below such a run it is
a $C_i$ pattern. To be precise, take the first pair step among the first $H_0+1$ steps. At
least $H_0$ steps remain after it. The first assertion forces that same pattern in every legal
labeling of the truncation. All later states up to the root are determined by the orientations
on the path.

Truncating subtrees to leaves preserves legality. Conversely suppose all tested patterns are
legal and argue by induction on height. For a taller tree label its top truncation of height
$D+1$. Each child subtree is legal by induction. If a child has height at least $D$, the state
at its root agrees with the truncation by uniqueness. Shorter children are fully present. The
labelings therefore fit together at the root.
\end{proof}

\subsection{The finite equations}
First impose the monomial zeros for all illegal trees of height at most $2H_0+3$, with distinct
names at the leaves. Second, in every identity of $\mathcal R_4$ of arity $a$, replace each
binary symbol by its $C_i$. Use the same list of $H_0(a-1)$ fresh padding variables once each
in every term, in a fixed traversal order. Third, impose invariance under all permutations of
the padding variables in each single $C_i$ and in each two-vertex composition $C_i(C_j(x,y),z)$
or $C_i(x,C_j(y,z))$, with the padding variables suppressed from this notation. It suffices to
use transpositions. These identities leave the data inputs unchanged. These three groups define
the one-product list.

Consequently in every tree of composed $C_i$ the padding inputs may be permuted arbitrarily.
Indeed the internal vertices of the tree of operations form a connected graph, and the allowed
swaps within a block and across adjacent blocks generate the full symmetric group on the
padding positions. These equations hold after arbitrary substitutions.

\subsection{The model and the cost of each code position}

Use $V$ now for an $\mathcal R_4$-algebra of dimension $d_V$, with products $\mu_i$. Form the direct sum
\[
   A= V\oplus Kt\oplus\bigoplus_{p} P_p,\qquad
   P_p=\bigoplus_{i:\,p\text{ a prefix of }w_i} V_i ,
\]
where the outer sum runs over proper prefixes and each $V_i$ in each summand is a separate copy
of $V$. The total dimension is at most $(1+M H_0)d_V+1$ for $M$ product symbols. On $V\times V$
take the product with value $(\mu_i(x,y))_i$ in $P_\epsilon$. A product of a vector of $P_p$
with $t$ on the appropriate side keeps only coordinates whose words have the extended prefix.
Send them to that prefix space, or send the unique final coordinate to $V$ upon completion of a
word. Set all remaining products to zero. This table has exactly the allowed types whenever its
output is nonzero.

Let $\pi$ and $\eta$ be the projection to $V$ and the coefficient of $t$, respectively. The
first assertion of Lemma~\ref{lem:one-sync} and multilinearity give, for arbitrary inputs in
$A$,
\begin{equation}\label{eq:one-exact}
 C_i(x,y;t_1,\ldots,t_{H_0})
    =\left(\prod_{j=1}^{H_0}\eta(t_j)\right)\mu_i(\pi x,\pi y)\in V.
\end{equation}
In particular no other component survives. Thus all three groups of identities hold. The
translated equations have a common scalar factor on all their terms.

To transfer a single generator, use $g+t$
where $g$ generates the desired cyclic subalgebra of $V$ and $t$ is the padding
vector. Projection to the data space spans the original
cyclic algebra by \eqref{eq:one-exact}. Conversely expand any word in the two initial summands.
Each term ending in data is either one leaf or a complete code applied to two data subtrees,
since no initial prefix states were present. A term with $j$ data leaves thus has exactly
$H_0(j-1)$ padding leaves and projects to the corresponding original word. The generated
algebra has length at least the original one.

At each incomplete level $0\le l<H_0$ merge coordinates with the same remaining suffix by
adding them. This is a quotient because the next bit acts in the same way on coordinates with
identical suffix, and data and padding are unchanged. At level $l$ the generated subspace is
contained in the image of
\[
 \bigoplus_{|p|=l}(V\otimes V)\longrightarrow
    \bigoplus_{|\sigma|=H_0-l} V,\qquad
 (x\otimes y)_p\longmapsto(\mu_{p\sigma}(x,y))_\sigma ,
\]
where an absent code means zero. This follows by forming a pair of data inputs and reading the
prefix $p$. Define multiplicities as follows.
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Cut after $l$ bits & $m_l$ & What distinguishes the roles\\ \midrule
$0\le l\le b+6$ & 1 & No identifier bit read\\
$l=b+7$ & 2 & First identifier bit\\
$b+8\le l\le 2b+8$ & 4 & Full identifier on each side of the cut\\
$l=2b+9$ & 2 & Last identifier bit still to read\\
$l=2b+10$ & 1 & Only the final one remains\\
\bottomrule
\end{tabular}
\end{center}
The complete data contribute once more, giving
\begin{equation}\label{eq:rho}
                    \rho=1+\sum_{l=0}^{H_0-1}m_l=5b+17 .
\end{equation}

Use the full extended table of Section~\ref{sec:insert} as $V$, with the designated
generator of its cyclic subalgebra. For the original steps the image rank at a cut is at most $m_l\dim
V$. At the early cuts there are $m_l$ possible prefixes and the second input is used only
through its $\tau$ coordinate. At the late cuts count the $m_l$ suffixes. In the middle, for a
given output basis vector and role there is at most one possible last step symbol. The output
determines the track position and letter of a writing step. For a recording step the pending
count determines whether $H$ or $J$ was last, and the level and position determine the record
independently of the selected side. The other flags are specified by the output. This proves
the bound four in the middle.

Branch outputs have $\mathbf z=2\mathbf a$, hence span $O(n(h+1)^2)$ dimensions. Each added
verification symbol outputs either private states or complete data of the tested track, in a
space of dimension $O((n+1)(h+1)^3)$. The chain has at most $a_0$ outputs. The number of operation symbols and of cuts within a code is fixed independently
of $n$ and $h$. Thus \eqref{eq:cost} holds with
$\gamma=\rho$, and the length estimate survives the quotient by data projection. A chain alone
can likewise be encoded at cost $O(a_0+1)$.

\subsection{Recovering comparisons inside an arbitrary model}

Pass to the associated grading $G$ of any generated one-product model. Let
$X=\bigoplus_{i=1}^{H_0+1}G_i$. In a legal tree on degree-one inputs, trace a subtree labeled
$V$ down its final padding steps. If a leaf in a prefix state interrupts this process, the
subtree has at most $H_0+1$ leaves. Otherwise it ends in a complete $C_i$ on two subtrees
labeled $V$. This recursively parses the data subtrees into composed codes on $X$ with padding
from $G_1$. A top prefix state uses at most $H_0-1$ further padding steps above a pair or a
leaf. If $D_*$ is the largest number of data leaves in any nonzero composition on $X$ with
arbitrary independent padding in $G_1$, a parsed $V$-subtree with $j$ data leaves
has at most
\[
       (H_0+1)j+H_0(j-1)=(2H_0+1)j-H_0
\]
ordinary leaves. The top can combine at most two such subtrees and $H_0-1$
padding leaves, or start with a prefix leaf. Hence
\[
                  L\le 2(2H_0+1)D_*.
\]
The maximum exists by positivity of the grading, and a single data leaf is allowed.

Fix a detected composition with $D_*$ data leaves labeled in a homogeneous basis of $X$, a
linear functional detecting its value, and the ordered list of $H_0(D_*-1)$ padding vectors
used. Define $f$ on all $\mathcal R_4$ words on these basis labels in weight $D_*$ by using
that fixed list in their encoded expressions and applying the functional. Padding order is
immaterial by the permutation equations. For a substituted identity in a context, allocate the
same padding sublists to the context and to each substituted subtree on both sides. Use the
remaining vectors for the translated identity. Thus $f$ respects every contextual substitution.
This argument uses no specialization to equal padding vectors, which could lose a nonzero value
in positive characteristic.

For weight $j\ge2$ in \eqref{eq:rankbudget}, evaluate each row with the first $H_0(j-1)$
parameters and each column with the rest. A row of larger weight paired with a column for
smaller weight gives zero, since the composition has more than $D_*$ data leaves. At equal
weights the matrix is the required one by symmetry. The combined matrix is block triangular and
factors through $\bigoplus_{i\ge2}G_i$. Taking a full-rank square minor in each diagonal block
proves \eqref{eq:rankbudget}. Lemma~\ref{lem:path} now gives the coarse upper bound.

\subsection{Charging incomplete codes to the same dimension budget}

\begin{lemma}[Four possible final steps]\label{lem:role}
In Lemma~\ref{lem:rank} retain just the rows satisfying
\[
                a_j>\lceil z_j/2\rceil \quad\text{on every track}.
\]
There are $\prod_j h_j^2$ such rows. Each can be written, with unchanged value, as a step of
any prescribed role applied to a composite data tree and one auxiliary leaf.
\end{lemma}
\begin{proof}
On a track with $p=\lceil z/2\rceil$ the strict inequality supplies an unused upper letter
inside the row. Move the last such letter to the outside by commutation for the writing role.
If $z$ is odd the first $H$ is already inside and may be placed last for the recording role. If
$z=2p$ is even, make one more comparison on that track \emph{inside the row}. Move the new
$H,J$ above all the remaining upper letters of the row. The last step is now $J$. At $p=0$
choose the same side toward $B_2$ as in the original construction. The extra comparison is
possible because $p<a\le h$ and the lower gap has the matching length. All transformations are
identities on the row itself. Its data input contains the branch. For each $a=1,\ldots,h$ the
allowed $z$ are $0,\ldots,2a-2$, giving the count.
\end{proof}
For each interval retain the rows in Lemma~\ref{lem:role}. They have data weights $3\le j<D_*$,
contain a branch and have a branch above them. Use the original restoring contexts, including
any part set aside during Lemma~\ref{lem:path}. For each $l$ take one role for each represented
identifier prefix at the early cuts, all four in the middle, and one for each remaining
identifier suffix at the late cuts. For each chosen role and retained row use its last-step
representation. Take as a new row the two encoded children multiplied together, followed by
just the first $l$ bits of the step code. A column completes the actual suffix and applies the
restoring context. Use the first $H_0(j-2)+l$ parameters in the row and the rest in the column. For a complete row use the allocation of
Section~\ref{sec:one-product} above, with $H_0(j-1)$ parameters in the row.

\paragraph{Separating levels.}
Expand the data labels into ordinary words on degree-one inputs. By Lemma~\ref{lem:one-sync},
any complete composite code forces $V$ in a legal labeling. In a partial row at least one child
is such a composite, forcing the initial pair to use $(V,V)$ and then the indicated prefix. The
outer context requires $V$ at its hole because it contains a complete block above the hole. A
prefix after $l$ bits requires exactly $H_0-l$ more steps to reach $V$ for the first time. A
positive return from $V$ needs at least $H_0+1$ steps. A column supplies at most $H_0$ bits
before the context. Thus distinct stages, including the complete rows, pair to zero by the
forbidden patterns. In a common incomplete stage the bits must form an actual code. If a row of
weight $j'$ meets a column for weight $j$ at that cut, the resulting code composition has
$D_*+j'-j$ data leaves and $H_0(D_*+j'-j-1)$ padding inputs. For $j'>j$ it vanishes
by maximality, even if a padding vector repeats or the assembled code changes the
product symbol. For $j'=j$ each padding position is used exactly once. Its value under
the detecting functional is therefore $f$ of the spliced word.

\paragraph{Separating roles and counts.}
At the same weight and stage, two different selected roles cannot assemble a valid code. At an
early cut their prefix bits contradict the second identifier. In the middle the full
identifiers disagree. At a late cut the remaining bits contradict the first identifier. Within
a role, a mixed code can name another product, but its reserved bit forces an original step. It
still writes on the same track or records on the same track. A writing step preserves every second flag. For a recording step the composite
data child fixes the incoming second flag, $+$ before $H$ and $*$ before $J$.
Although a changed $J$ may change its output from $0$ to $+$ or conversely, both
of these flags represent even counts.

For precision, take the row indexed by $(\mathbf a',\mathbf z')$ and the column for $(\mathbf
a,\mathbf z)$ as in Lemma~\ref{lem:rank}. The next operation of the restoring
context requests an old data type, so nonvanishing requires $e'_j=e_j$ on every track.
Let $\epsilon_j$ indicate use of the extra comparison on track $j$ in
Lemma~\ref{lem:role}. It is one precisely for the recording role on that track with
even pending count. Thus the row and the column have the same $\epsilon_j$. The pending steps on this
track number
\[
         z_j+e'_j+2\epsilon_j=2(p_j+\epsilon_j).
\]
They must invert exactly $p_j+\epsilon_j$ comparisons on the side toward $B_2$. A changed
record may invalidate an inverse, in which case the test vanishes. Otherwise the side is fixed
until the control becomes idle. The restored widths below and above $B_1$ are respectively
\begin{align*}
 h_j-p'_j-\epsilon_j+(p_j+\epsilon_j)&=h_j-p'_j+p_j,\\
 (h_j-a_j)+(a'_j-p'_j-\epsilon_j)+(p_j+\epsilon_j)
     &=h_j+a'_j-a_j-p'_j+p_j .
\end{align*}
The untouched gap forces $p'_j=p_j$ and then $a'_j=a_j$, recovering $z'_j=z_j$ as well. For
equal indices we used the same representation on both sides, so the entry detects the original
value.

All these rows lie in ordinary degrees above one. The diagonal minors just proved, separated by
level and triangular in weight, therefore give
\[
       B\ge\rho\,m h_1^2 h_2^2\ge \rho\,m h^4,\qquad m\le P(h) .
\]
Every fixed width has a finite walk bound. If $m\to\infty$ then $h\to\infty$,
allowing replacement of $h^4$ by $(1-o(1))(h+1)^4$.
Section~\ref{sec:finish} now gives the sharp upper bound.

\subsection{Choosing the code size}
For a fixed relation and test, all choices of $b$ large enough for distinct identifiers $v_i$
work. In the literal variant the verification machine is fixed, reading its literal from the
input. The synchronous relation before the orientation change needs $O(1+\log b)$ states, by
taking a product with a fixed-string check. Reversal and the union for orientations can be done
nondeterministically, followed by one determinization. The resulting automaton has at most
$2^{O(1+\log b)}$ states. With two tracks, the number of comparison products is polynomial in
this number, by their explicit indices. The extra verification and chain symbols are
independent of $b$. Hence $2^{b-1}$ eventually exceeds the number needed in each of the two
reserved groups. This proves the last assertion of Theorem~\ref{th:transfer} and completes the
proof of Theorem~\ref{th:main}.

\begin{remark}
Theorem~\ref{th:main} classifies the exponents attainable by varying a finite list.
It supplies no decision procedure for the growth of a given list. The finite field enters
only in obtaining a bounded-time certificate from an arbitrary model. The constants $2$
and $5b+17$ describe the two constructions of Theorem~\ref{th:transfer}. Their optimality
among possible encodings is not required.
\end{remark}

\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.

\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small\raggedright}

\end{document}